\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={The leading constant in the robustness of Chow parameters},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 018. Research preprint. Partial Lean verification. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\one}{\mathbf 1}
\newcommand{\cube}{\{-1,1\}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\lp}{\log_2}
\newcommand{\TT}{\mathsf T}
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 018 \quad / \quad PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink}The leading constant in the robustness\\[1mm] of Chow parameters\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 28 December 2026 \quad / \quad Version 1\par}
\end{center}
\begin{abstract}
How much precision is needed to recover an affine threshold on the uniform
sign cube from its mean and its correlations with individual bits?
Write $D=\lp(1/\epsilon)$. Cortooms proved that the infimum Euclidean
Chow distance at mean absolute error at least $\epsilon$ has negative
logarithm of order $D\lp D$. We determine this logarithm to within
$O(D)$, obtaining $\frac12 D\lp D+O(D)$. This holds both for bounded
competitors and for Boolean ones. At the smallest positive Boolean Chow distance on an $N$-bit cube,
the largest possible mean absolute error against a Boolean competitor
is $2^{-(2+o(1))N/\lp N}$. We also obtain the leading constant in the joint
bound on integer weights for approximation. The proof uses the entropy
of sums of random cube points to control the index of a lattice and the
size of a linear form at the same time.
\end{abstract}

\section{How far can the answers move?}
Consider a vote on three independent uniform signs $x_1,x_2,x_3$.
Majority has mean zero and correlation $1/2$ with each voter.
Change its answers at $(1,1,-1)$ and $(-1,1,-1)$. The mean stays
zero, as do the changes in the last two correlations. The first
correlation drops by $1/2$. Two errors have left just one trace
in the measurements. On a larger cube, how many errors can one
trace hide?

Write $\Ch(g)=\EE[g(x)(1,x)]$ for the Chow vector of a function on
$\cube^n$. All cube averages are uniform. A threshold $f$ is the sign
of an affine form with a fixed answer at zero. It has a strict
representation since a small change of the constant resolves all
ties. Chow's theorem~\cite{Chow} says that the vector determines
$f$ exactly. Indeed, for another function $g$ valued in $[-1,1]$,
multiplying $f-g$ by the strict score gives a nonnegative function
which is positive at every disagreement. Its expectation is the
scalar product of the score coefficients with $\Ch(f)-\Ch(g)$.

The difficulty with this argument is quantitative. The score can be
tiny on many inputs compared with the norm of the coefficients.
Define the guaranteed separation
\[
  \kappa(\epsilon)=\inf\left\{\|\Ch(f)-\Ch(g)\|_2 :
  \begin{array}{l}
  n\ge1,\quad f\text{ an affine threshold on }\cube^n,\\
  g:\cube^n\to[-1,1],\quad \EE |f-g|\ge\epsilon
  \end{array}\right\}.
\]
Denote by $\kappa_{\rm B}$ the same infimum with $g$ Boolean, taking
values in $\cube$. In this case $\EE|f-g|=2\Pr(f\ne g)$.
Logarithms are to base two unless written $\ln$.

\begin{theorem}\label{th:chow}
For $D=\lp(1/\epsilon)$ as $\epsilon\downarrow0$,
\[
 \lp(1/\kappa(\epsilon))=\tfrac12 D\lp D+O(D),
 \qquad
 \lp(1/\kappa_{\rm B}(\epsilon))=\tfrac12 D\lp D+O(D).
\]
\end{theorem}

De, Diakonikolas, Feldman and Servedio~\cite[Theorem~7 and Section~9]{DDFS}
asked for the optimal quantitative bound. This is also the degree-one
case of the precision question of Diakonikolas and Kane~\cite[Section~5]{DK}.
Cortooms~\cite[Theorems~1--3]{Cortooms} established the order
$\Theta(D\lp D)$, including Boolean competitors, and the joint order
of the weight bound below. We refine that result. For instance, for
each fixed $c>1/2$, precision $2^{-cD\lp D}$ in Euclidean norm suffices
for all sufficiently large $D$, while every fixed $0<c<1/2$ fails
even against Boolean competitors. We do not give an exact finite
modulus or address higher-degree thresholds.

Write $R(\delta)$ for the supremum of the function distance
at Chow distance at most $\delta$. For $L=\lp(1/\delta)$ we obtain
\[
  \lp(1/R(\delta))
   =\frac{2L}{\lp L-\lp\lp L+O(1)} .
\]
Indeed, substitute $D=2L/(\lp L-\lp\lp L+c)$ in the bounds
of Theorem~\ref{th:chow}. Then $\lp D=\lp L-\lp\lp L+1+o(1)$.
A sufficiently large positive constant $c$ forces
$\kappa(2^{-D})>\delta$ and a sufficiently negative one forces
$\kappa_{\rm B}(2^{-D})<\delta$. This sandwiches the supremum
for either choice of competitors.
Section~\ref{sec:sharp} shows that this asymptotic is possible even
with the dimension prescribed and the measurement error as small
as the Boolean grid permits.

\paragraph{Integer weights.}
Let $W_p(n,\epsilon)$ be the maximum, over thresholds on $n$ bits,
of the smallest $\ell_p$ norm of an integer affine representation
of a threshold disagreeing with it on a fraction at most $\epsilon$
of the cube. Include the constant in the norm.

\begin{theorem}\label{th:weight}
Uniformly as $M=\min(n,\lp(1/\epsilon))$ tends to infinity,
for $p=2$ and $p=\infty$,
\[
  \lp\big(W_p(n,\epsilon)/\sqrt n\big)
        =\tfrac12 M\lp M+O(M).
\]
The lower bound holds even if the constant may be real and is free.
\end{theorem}

\paragraph{What fixes the coefficient?}
We use Cortooms's idea of preserving small scores exactly and
keeping all other scores beyond a margin. The new estimate lies
in how much this costs. A dense set of small scores lies in a
subspace of codimension $r$ at most about $D$. After projection
onto independent coordinates, its points occupy a fraction at
least about $2^{-(D-r)}$ of a cube. To exploit that density,
we add $O(D)$ independent points. The resulting entropy deficit
costs at most $\frac12\lp D+O(1)$ bits per missing bit.
A lattice estimate turns this into a bound on a determinant
\emph{times} the residual score norm. The remaining $r$ directions
cost at most $\frac12 r\lp r+O(D)$ bits by a minor bound.
The two costs add up to at most $\frac12 D\lp D+O(D)$.
For sharpness a large row of an inverse sign matrix gives the
number of times to flip each of several inputs. We realize
these counts using distinct words on a larger cube.

\section{Keeping the score near the decision boundary}\label{sec:reduce}
Let $U$ be uniform on $\cube^n$ and $S=a\cdot U$.
For an integer $d\ge2$ write $K_d=2^{\frac12 d\lp d+O(d)}$ as
an upper bound with an absolute constant in the $O(d)$ term.
A factor $2^{O(d)}$ can be absorbed in this notation. Taking a
fixed power larger than one would change the asserted coefficient.

\begin{proposition}\label{prop:score}
If $\Pr(|S|\le1)\ge 2^{-d}$, then for all sufficiently large $d$
there exists $b$ with $\|b\|_2\le K_d$ such that outside a set
of probability at most $2^{-d^2}$,
\[
 b\cdot U=S\quad (|S|\le1),\qquad
 \operatorname{sign}(S)\,(b\cdot U)\ge1\quad (|S|>1).
\]
\end{proposition}

\subsection{Discarding dependence on the ambient dimension}
For $\beta>0$, suppose a uniform $y\in\cube^n$ satisfies
\[
           |a\cdot y-t|\le\beta
          \quad\text{with probability at least }2^{-d}.
\]
We will use
\begin{equation}\label{eq:scalar}
    |\{i:|a_i|>\beta\}|\le C4^d,\qquad
    \bigg(\sum_{|a_i|\le\beta}a_i^2\bigg)^{1/2}
                            \le C2^d\beta .
\end{equation}
For the first bound, condition on the smaller coordinates
and flip signs to make the large coefficients positive.
The subsets of positive signs among the $s$ large positions
giving scores in this interval form an antichain, since
a single extra term increases the score by more than
$2\beta$. A uniformly permuted maximal chain hits at most
one member and hits each set of size $j$ with probability
$1/\binom{s}{j}$. Hence the conditional probability is
at most $\binom{s}{\lfloor s/2\rfloor}/2^s\le C/\sqrt s$
for $s>0$.

For the other bound, assume $\beta>0$ and condition instead
on the large coordinates. Write $\sigma$ for the norm of
the remaining coefficients and $Y$ for their signed sum.
The function
\[
    K(v)=\int_{-1}^1(1-|u|)\exp(iuv)\,du
           =\left(\frac{\sin(v/2)}{v/2}\right)^2
\]
is nonnegative and bounded below by an absolute positive
constant on $[-1,1]$, with $K(0)=1$. For any shifted center
$t'$ the expected value of $K((Y-t')/\beta)$ is bounded
above by
\[
   \int_{-1}^1\prod_{|a_j|\le\beta}|\cos(u a_j/\beta)|\,du
   \le \int_{-1}^1\exp(-u^2\sigma^2/(2\beta^2))\,du
   \le C\beta/\sigma
\]
when $\sigma>0$. The middle inequality follows by integrating
$\tan v\ge v$ for $0\le v\le1$. This proves~\eqref{eq:scalar}.
\subsection{Returning to the full cube}
\begin{proof}[Proof of Proposition~\ref{prop:score}]
Split $S=A+T$ at coefficient magnitude one, with $A$ the sum
of the terms above one in magnitude. By~\eqref{eq:scalar},
$A$ has at most $C4^d$ terms and the coefficient norm of $T$
is at most $C2^d$. Take $B=C' d2^d$ with $C'$ large enough
that $\Pr(|T|>B)\le 2^{-d^2}$. Indeed each independent sign
of coefficient $v$ contributes $\cosh(vt)\le\exp(v^2t^2/2)$
to the moment generating function at $t$, and optimizing the
exponential tail bound gives the claim.

The event $|A|\le 1+B$ has probability at least $2^{-d-1}$.
Apply Theorem~\ref{thm:core} below on the coordinates of $A$
with parameter $d+1$ and width $1+B$. If there are no such
coordinates keep $T$ alone. The compressed sum agrees with $A$
inside the interval and otherwise has its sign and magnitude
at least $1+B$. Adding back $T$ gives the asserted conclusions
whenever $|T|\le B$. The norm bound follows because
$(1+B)(d+1)^{(d+1)/2}2^{O(d)}\le d^{d/2}2^{O(d)}$.
\end{proof}

\subsection{The lower bound on measurement distance}
Homogenize using an independent sign $z$. The functions
$F(z,x)=zf(zx)$ and $G(z,x)=zg(zx)$ have the same distance as
$f,g$, and their vectors of first moments are exactly
$\Ch(f),\Ch(g)$, including the mean in the first position.
A strict affine score for $f$ gives a strict homogeneous score
for $F$ by multiplying its constant by $z$.

Let $d=\lceil\lp(8/\epsilon)\rceil$. Divide this homogeneous
score by the smallest attained positive magnitude whose closed
central interval has mass at least $2^{-d}$. The resulting
$S$ satisfies both $\Pr(|S|\le1)\ge 2^{-d}$ and
$\Pr(|S|<1)<2^{-d}$. The strict inequality inside the second
event matters if there is an atom at the boundary.

Apply Proposition~\ref{prop:score} and let $S'=b\cdot(z,x)$.
Since $(F-G)F=|F-G|$, off the exceptional set
$(F-G)S'$ is nonnegative, and is at least $|F-G|$ when
$|S|\ge1$. With $p$ the exceptional probability, this gives
\[
 \|b\|_2\,\|\Ch(f)-\Ch(g)\|_2
 \ \ge\ \EE[(F-G)S']
 \ \ge\ \epsilon-2^{1-d}-2p-2\|b\|_2\sqrt p
 \ \ge\ \epsilon/2
\]
for all sufficiently small $\epsilon$, by Cauchy--Schwarz,
$\EE (S')^2=\|b\|_2^2$ and $p\le 2^{-d^2}$.
This proves the upper bound on the logarithm in
Theorem~\ref{th:chow}, since $d=D+O(1)$.

In fact the two infima in that theorem are equal at every
$\epsilon$. Ignore $t+1$ extra signs in $f$. Conditional on $x$,
choose the fraction of antipodal pairs of extra words on which
the Boolean answer is positive by rounding $(1+g(x))/2$ to a
multiple of $2^{-t}$, down if $f(x)=1$ and up otherwise.
This cannot decrease the distance. All extra correlations vanish,
and the change in the old Chow vector is at most $2^{1-t}$ by
Bessel's inequality applied to the conditional means. Let $t$
tend to infinity. This argument does not control the dimension
needed to realize a particular measurement error.
\section{Compressing scores in bounded dimension}
Throughout the proof of the next theorem constants in $O(d)$ may depend
on the fixed constant $C_0$.

\begin{theorem}[Exact compression on an exponentially bounded cube]\label{thm:core}
Fix $C_0>0$. Suppose $d\ge 2$ is integral, $1\le m\le 2^{C_0 d}$,
$\beta>0$ and $a\in\R^m$. Suppose $E\subseteq\cube^m$ is symmetric
under negation, has density at least $2^{-d}$ and satisfies $|a\cdot x|\le\beta$
on $E$. There exists $b\in\R^m$ with
\[
 \norm b_2\le\beta\, 2^{O(d)}d^{d/2}
\]
such that on the whole cube $b\cdot x=a\cdot x$ whenever $|a\cdot x|\le\beta$,
$b\cdot x\ge\beta$ whenever $a\cdot x>\beta$, and
$b\cdot x\le-\beta$ whenever $a\cdot x<-\beta$.
\end{theorem}

\paragraph{Strategy.}
Find a dense portion of $E$ with stable span $S$, of codimension $r$.
Its integer structure has a size $h$ defined below.
To control directions inside $S$, we pay $2^{O(d)}d^{(d-r)/2}/h$.
To handle directions perpendicular to $S$, the cost is
$2^{O(d)}h\,r^{r/2}$. These factors multiply, so the two occurrences
of $h$ cancel. The first estimate comes from adding $N$ independent
words, where $N$ is a large constant times $d$. Entropy charges about
$\tfrac12\log N$ bits for each bit of lost density. A Fourier bound on
the same sum detects both its modular restrictions and its small width
in one real direction.

\section{An entropy estimate for repeated sums}
Use Shannon entropy $H$ and relative entropy $D_{\rm KL}$ in bits.
\begin{lemma}\label{ent}
Let $X\in\{0,1\}^s$ have fair individual coordinates, without any
independence requirement. For an integer $N\ge1$, let $S_N$ be the sum of $N$ independent copies
of $X$. Write $P_N$ for the law of $s$ independent
$\operatorname{Bin}(N,1/2)$ variables. Then
\[
 D_{\rm KL}(\mathcal L(S_N)\Vert P_N)
 \le (s-H(X))\bigl(\tfrac12\log N+O(1)\bigr).
\]
\end{lemma}
\begin{proof}
Put $H_B=H(\operatorname{Bin}(N,1/2))$.
Adding an independent uniform variable on $[-1/2,1/2]$ preserves this
entropy as differential entropy. The Gaussian maximum entropy bound
at variance $N/4+1/12$ gives $H_B\le\tfrac12\log N+O(1)$.
The divergence on the left is $sH_B-H(S_N)$ because all marginal laws
are binomial.

For coordinate $i$ let $U=(X_1,\ldots,X_{i-1})$, let
$b=\E[2X_i-1\mid U]$, and put $a=H(X_i\mid U)$. Thus $\E b=0$.
Condition on all $N$ copies of $U$, yielding independent signs with
biases $b_1,\ldots,b_N$. Denote the conditional law of their count
of positive signs by $Q$, and write $P=\operatorname{Bin}(N,1/2)$.
The density of the signs with respect to the uniform cube is
$\prod_{j=1}^N(1+b_j y_j)$. Conditional expectation on the count is
averaging over all permutations. Thus the Walsh coefficient
of the symmetrized density on each set of size $k$ equals
$\binom Nk^{-1}\sum_{|J|=k}\prod_{j\in J}b_j$.
Parseval and independence of the histories, using $\E b=0$, give
\[
 \E[1+\chi^2(Q\Vert P)]
 =\sum_{k=0}^N\binom Nk^{-1}
     \E\left(\sum_{|J|=k}\prod_{j\in J} b_j\right)^2
 =\sum_{k=0}^N(\E b^2)^k .
\]
Here $\chi^2(Q\Vert P)=\sum_j (Q(j)-P(j))^2/P(j)$.
For two different subsets in the square, a bias in their
symmetric difference occurs just once, independently of all
others. Those terms vanish. By Jensen first for $Q$ applied
to the log of its likelihood ratio and then over the histories,
$\E D_{\rm KL}(Q\Vert P)\le\log \E[1+\chi^2(Q\Vert P)]$.

For completeness the binary entropy at $(1+b)/2$ is at most
$C\sqrt{1-b^2}$ since the ratio extends continuously to zero at
both endpoints. Also $1-H((1+b)/2)\ge b^2/(2\ln 2)$, where $H$
in this scalar expression denotes binary entropy, by the second
derivative bound. Thus $1-\E b^2\ge a^2/C^2$ and
$\E b^2\le 2\ln(2)(1-a)$.
If $a\ge 3/4$, the log of the geometric sum is at most $C'(1-a)$.
If $0<a<3/4$, it is at most $2\log(C/a)$.
The average divergence also equals $H_B-\E H(Q)\le H_B$.
In the latter range take the convex combination
$(1-a)H_B+2a\log(C/a)\le(1-a)(H_B+O(1))$.
For $a=0$ use just $H_B$. Hence in every case the conditional
entropy deficit is at most $(1-a)(H_B+O(1))$.
In the chain rule for $H(S_N)$, conditioning on all preceding
bits of all copies can only reduce the conditional entropy compared
with conditioning on their sums. Summing the deficits and using
$\sum_i H(X_i\mid X_1,\ldots,X_{i-1})=H(X)$ proves the lemma.
\end{proof}

\section{A modular restriction and a slab}
For a full-rank sublattice $\Lambda\subseteq\Z^s$ let
$\Lambda^*=\{u\in\R^s:\langle u,x\rangle\in\Z\text{ for all }x\in\Lambda\}$.
If $h=[\Z^s:\Lambda]$, the $h$ characters of $\Z^s/\Lambda$ are
represented by $\Lambda^*/\Z^s$. These facts follow, for instance,
by writing $\Lambda=M\Z^s$ and $\Lambda^*=M^{-\mathsf T}\Z^s$.

\begin{lemma}\label{joint}
Fix an integer $d\ge 2$, a number $0\le q\le d$ and $1\le s\le 2^{C_0 d}$.
Let $F\subseteq\cube^s$ be symmetric under negation, with density at
least $2^{-q}$. Suppose deleting any subset of at most $2^{-3d}2^s$
words leaves a set spanning $\R^s$.
Suppose $F\subseteq\Lambda$ and $(x-x')/2\in\Lambda$ for $x,x'\in F$,
and $|\langle w,x\rangle|\le 1$ on $F$. Then
\[
 h\sqrt{1+\norm{w}_2^2}\le 2^{O(d)}d^{q/2}.
\]
\end{lemma}

\begin{proof}
For uniform $x\in F$ put $X=(x+\one)/2$.
The coordinates are fair, $s-H(X)\le q$, and all values of $X$
belong to one coset of $\Lambda$. Take $N=\lceil A d\rceil$ for a
sufficiently large constant $A=A(C_0)$. The sum $S_N$ lies in one
coset $a+\Lambda$ and satisfies
$|\langle w,S_N-N\one/2\rangle|\le N/2$.
By Lemma~\ref{ent}, the probability $p$ of these same two conditions
under $P_N$ satisfies
\[
 p\ge 2^{-O(d)}d^{-q/2}.
\]
Indeed relative entropy of a law supported on an event is at least
the log reciprocal of its reference probability.

\paragraph{Fourier upper bound.}
Write $Z\sim P_N$. Majorize the slab indicator by
$e^{1/4}\exp(-\langle w,Z-N\one/2\rangle^2/N^2)$.
Use the Gaussian Fourier integral
$e^{-b^2/N^2}=\sqrt\pi N\int_\R e^{-\pi^2N^2t^2}e^{2\pi i tb}\,dt$
and the finite character average for the coset.
The modulus of the characteristic function of $Z$ at $u$ is
$\prod_i|\cos(\pi u_i)|^N\le
\exp(-cN\,\mathrm{dist}(u,\Z^s)^2)$ for absolute $c>0$.
Bounding the nearest-lattice Gaussian by the sum over all integer
translates and decreasing $c$ if necessary gives
\[
 p\le\frac{CN}{h}\sum_{z\in\Lambda^*}
 \int_{\R}\exp\left(-cN(\norm{z+tw}_2^2+t^2)\right)\,dt .
\]
Set $G=I+ww^{\mathsf T}$. Completing the square in $t$ yields
\begin{equation}\label{p}
 p\le\frac{C\sqrt N}{h\sqrt{1+\norm{w}_2^2}}
 \sum_{z\in\Lambda^*} \exp(-cN z^{\mathsf T}G^{-1}z).
\end{equation}

\paragraph{Short rows for the Gaussian sum.}
Among coordinates select an inclusion-maximal set $J$ such that
for distinct subsets of $J$, their indicator difference $u$
satisfies $u\notin\Lambda$ or $|\langle w,u\rangle|>1$.
Two distinct members of $F$ agreeing off $J$ would violate this property
via their half-difference. Hence $k=|J|\le q$.
For each $i\notin J$, maximality supplies
\[
 u_i=e_i-\sum_{j\in J} c_{ij} e_j\in\Lambda,\qquad
 c_{ij}\in\{-1,0,1\},\qquad |\langle w,u_i\rangle|\le 1.
\]
Use the linear lift $U(x)=(x,\langle w,x\rangle)$,
whose inner product matrix is $G$. In a coordinate ordering
the first $s-k$ lifted rows have the form $(e_i,z_i)$ with
$\norm{z_i}^2\le k+1$. They are independent.
Let $P$ denote the orthogonal projection in $\R^{s+1}$ perpendicular
to these lifted rows. It has rank $k+1$. For a uniform cube word $x$,
$\norm{P(x,0)}_2\le C\sqrt d$ except on probability $2^{-3d}$.
To see this, take a $1/2$-net of the unit sphere of the image of $P$
of size at most $5^{k+1}$ by disjoint ball packing. Each directional
test has tail at most $2e^{-u^2/2}$ at level $u$, by the product of
cosh moment generating functions. The norm is at most twice the
maximum absolute test. On $F$ the last coordinate of $U(x)$ costs at most one.
The spanning hypothesis thus allows us to complete the rows with
$k$ words of $F$ whose lifted projections have norm at most
$C\sqrt d+1$.

\paragraph{Gram--Schmidt estimate.}
Let $\ell_j$ be the successive perpendicular lengths of these $s$
lifted rows, the first $s-k$ taken in any fixed order.
The Gaussian sum in~\eqref{p} is at most
\[
 \prod_{j=1}^s \sum_{n\in\Z}\exp(-cN n^2/\ell_j^2).
\]
Indeed the lift identifies $\R^s$ with metric $G$ isometrically
with the graph of $w$ in $\R^{s+1}$, and the dual norm is
$z^{\mathsf T}G^{-1}z$ in squared form. The integer span of our
rows is a sublattice, so its dual contains the required dual.
In Gram--Schmidt coordinates the requirement of integer pairing
with row $j$ forces coordinate $j$ into a translate of
$\ell_j^{-1}\Z$ determined by the previous coordinates.
Sum from last coordinate to first. A translated one-dimensional
Gaussian sum is maximal at zero, by the Fourier series of its
periodization, whose coefficients are positive Gaussians.

All $\ell_j^2\le C d$. The last $k$ factors are therefore bounded
by $C^k$. For any subsequence of $b$ early rows the product of its
original squared lengths is at most the squared volume obtained
by deleting other rows, as removing preceding constraints increases
perpendicular lengths. This volume squared is
$\det(I_b+ZZ^{\mathsf T})=\det(I_{k+1}+Z^{\mathsf T}Z)$ with $Z$
having rows $z_i$ of the subsequence. It is at most
$(1+b)^{k+1}$ by the trace bound and arithmetic--geometric mean.
Thus at most $O(d\log(d+1))$ early lengths have $\ell_j^2>2$,
since $2^b\le(1+b)^{d+1}$ forces this bound.
Among those, at most $O(d)$ have $\ell_j^2>\sqrt d$, by applying
the same inequality with $d^{b/2}$ on the left.
The latter factors cost at most $2^{O(d)}$. Those with
$2<\ell_j^2\le\sqrt d$ cost at most
$(1+C e^{-c A\sqrt d})^{O(d\log(d+1))}$.
The remaining at most $2^{C_0d}$ factors cost at most
$(1+C e^{-c A d/2})^{2^{C_0d}}$. Choosing $A$ large enough proves
the sum is at most $2^{O(d)}$. Comparing~\eqref{p} with the lower
bound on $p$ proves the assertion.
\end{proof}

\section{Counting bases and solving the remaining inequalities}
For context, disjoint bases give a concentration bound by
the methods of Hal\'asz, as in Ferber, Jain and
Zhao~\cite[Theorem~1.11]{FJZ} and Kwan and
Sauermann~\cite[Theorem~3.3]{KS}. We will count all bases,
including overlapping ones, by assigning a weight to each column.
\begin{lemma}\label{bases}
Let $Z$ be a rational $r\times m$ matrix of rank $r\ge 1$.
If $0<\alpha\le\Pr[Zx=0]$ on uniform sign words, the number $B$ of
independent $r$-subsets of its columns satisfies
$B\le C^r\alpha^{-2}$.
\end{lemma}
\begin{proof}
Clear denominators. Write $c_i$ for the columns, and let $p_i$ be
the fraction of bases containing $i$. Omit zero columns.
Put $f_i(t)=|\cos(2\pi c_i\cdot t)|$. Fourier inversion bounds the
atom by $\int_{[0,1]^r}\prod_i f_i(t)\,dt$.
The integrand equals the geometric mean, over all bases $J$, of
$\prod_{i\in J} f_i(t)^{1/p_i}$. H\"older bounds its integral by
the geometric mean of the corresponding integrals.
For each basis the map $t\mapsto(c_i\cdot t\bmod 1)_{i\in J}$ takes
uniform measure on the torus to uniform measure, as is seen by
testing all characters and using independence of the columns.
The basis integral is thus at most $\prod_{i\in J} C\sqrt{p_i}$,
by integrating $|\cos(2\pi u)|^{1/p_i}$ on $[0,1]$ using the
quadratic exponential bound about its maxima. Hence
\[
 \alpha\le C^r\prod_i p_i^{p_i/2}.
\]
The entropy of a uniform basis, recorded as its indicator vector,
is at most the sum of its marginal entropies. Therefore
$\log B\le\sum_i p_i\log(1/p_i)+r\log e$,
since $\sum_i p_i=r$. Combining the estimates proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:core}]
By scaling take $\beta=1$. Put $D=d+1$.
Starting with $E$, whenever possible intersect with a proper
linear subspace of its current span, while losing at most
$2^{-3D}2^m$ words in that step. This preserves symmetry and
strictly drops the dimension. A space of dimension $s$ contains
at most $2^s$ sign words by injective coordinate projection.
After $D$ such steps the surviving density would still exceed
$2^{-D}$ by the total losses, contradicting the dimension bound.
This also rules out running out of dimensions if $m<D$.
Call the final set $E_0$, its span $S$, its dimension $s\ge 1$,
and its codimension $r=m-s\le d$.
Any loss of at most $2^{-3D}2^m$ words from $E_0$ preserves the span,
or we could intersect with the smaller span.

\paragraph{A common integer index.}
Choose an $m\times s$ matrix whose columns form a basis of $S$
from $E_0$. Choose $s$ rows of maximal absolute determinant.
Reorder to put them first and multiply on the right by the inverse of
their square block. Thus
\[
 S=\{(x,Cx):x\in\R^s\},\qquad Z=(-C\ \ I_r),\qquad S=\ker Z.
\]
Every square minor of the rational matrix $C$ has absolute value
at most one. Indeed adding the complementary identity rows realizes
it up to sign as a maximal-order minor of $\binom{I_s}{C}$.
The same bound holds for every square minor of $Z$ by expanding
identity columns.
Let $\pi$ project onto the first $s$ coordinates,
$\Lambda=\{x\in\Z^s:Cx\in\Z^r\}$ and $h=[\Z^s:\Lambda]$.
This index is finite by rationality.
The column lattice $Z\Z^m=\Z^r+C\Z^s$ contains $\Z^r$ with index $h$,
by the map $x\mapsto Cx\bmod\Z^r$ on $\Z^s$ with kernel $\Lambda$.
Consequently any nonsingular matrix of $r$ rows from this column
lattice has determinant of absolute value at least $1/h$,
its lattice covolume.

\paragraph{Restrict the original score to $S$.}
Put $F=\pi E_0$ and write $a\cdot(x,Cx)=w\cdot x$.
By injectivity $F$ has density at least $2^{-(D-r)}$ and deleting
at most $2^{-3D}2^s$ words leaves full span.
We have $F\subseteq\Lambda$ and every half-difference belongs to
$\Lambda$, since the original words have sign entries in all coordinates.
By Lemma~\ref{joint} at $D$ and $q=D-r$,
\begin{equation}\label{boundW}
 h\sqrt{1+\norm w_2^2}\le 2^{O(d)}D^{(D-r)/2}.
\end{equation}
Set $a_0=(w,0)$, so $a-a_0$ vanishes on $S$.
If $r=0$, take $b=a_0$ and the theorem follows.

\paragraph{Extend to every cube word.}
For $r>0$ seek $b=a_0+Z^{\mathsf T}v$.
The required exact equalities and signed inequalities on $b\cdot y$
are a finite feasible system in $v$, since the row span of $Z$ is
$S^\perp$ and $a$ works. Its rows $Zy$ for $y\in\cube^m$ span
$\R^r$, since all sign words span $\R^m$.
The right sides after subtracting $a_0\cdot y$ have absolute values
at most $1+\sqrt m\,\norm w_2$.
There is a feasible $v$ determined by $r$ independent tight rows.
Indeed if the tight rows fail to span, move orthogonally to them
in a direction toward some nontight constraint until the first
new constraint is tight. This increases the rank. Equalities are
always tight.

Let $H$ have those $r$ rows. We have $|\det H|\ge 1/h$.
To bound its cofactors, observe that $H=YZ^{\mathsf T}$ with $Y$
a sign matrix. By Lemma~\ref{bases} applied to $Z$ using $E_0$,
at most $2^{O(d)}$ subsets of $r$ columns are independent.
Every independent $(r-1)$-subset extends to such a basis,
so there are at most $r\,2^{O(d)}$ of them. In Cauchy--Binet on a
cofactor, only these subsets contribute, each by at most
$r^{(r-1)/2}$ using Hadamard on $Y$ and the minor bound on $Z$.
This includes the empty determinant for $r=1$.
Cramer's rule, $m\le 2^{C_0d}$ and $\norm Z_{\rm op}\le\sqrt{rm}$
give
\[
 \norm b_2
 \le 2^{O(d)} r^{r/2}h\sqrt{1+\norm w_2^2}
 \le 2^{O(d)}r^{r/2}D^{(D-r)/2}
 \le 2^{O(d)}d^{d/2}.
\]
The second inequality uses~\eqref{boundW}. This proves all required
constraints simultaneously.
\end{proof}
\section{Sharpness even at the smallest Boolean Chow distance}\label{sec:sharp}

We construct a threshold $f$ and a Boolean rival $g$ whose
Chow vectors differ in just one coordinate, by the smallest
positive Euclidean distance possible for Boolean functions.
The useful feature is how many answers can change at this
distance. A row of a matrix inverse tells us how many times
to use each of several inputs. We will realize the repetitions
by adding bits without changing any of their first moments.

\subsection{Orthogonal blocks and a shift}

Alon and V\~u~\cite[Section~2]{AV} give stronger estimates
on the largest inverse entry. Their sign matrices of minimum
absolute determinant also have integral doubled inverses by
the cofactor formula. Schlesinger~\cite{Schlesinger} gives a closely related binary
construction combining a Hadamard matrix, a shift and two
three-dimensional blocks. See also Li~\cite[Theorem~2]{Li}
for a bounded-integer construction using a shift. Here we
delete a constant column, use one auxiliary block per size
occurrence and chain blocks of unequal sizes to track
the size of a particular row as the blocks vary.

\begin{lemma}\label{lem:inverse}
For every sufficiently large $n$ there is an invertible
$n\times n$ sign matrix $A$ for which
\[
  u^\TT=2e_j^\TT A^{-1}\in\ZZ^n,\qquad
  \lp\max_i |u_i|=\tfrac12 n\lp n+O(n)
\]
for some $j>1$.
\end{lemma}

\begin{proof}
Use a list of powers of two $h_1\ge\cdots\ge h_l\ge4$,
each appearing at most twice. Write $k=\sum_i h_i$,
$r=k-l$ and $H=h_1$. For each $h_i$, start from $(1)$
and iterate the construction
\[
            F\longmapsto
           \begin{pmatrix}F&F\\F&-F\end{pmatrix}
\]
up to order $h_i$. Delete the first column, which is all
ones, to obtain $X_i$. Its columns sum to zero and
$X_i^\TT X_i=h_i I$. Use $J$ for an all-ones matrix of
the required size. Let $X$ and $U$ be block diagonal
$k\times r$ matrices with respective blocks $X_i$ and
$(J+X_i)/2$. Let $P$ be the $r\times r$ matrix with ones
just above the diagonal and zeros elsewhere.

Use the binary matrix of order $2k+2l$
\begin{equation}\label{eq:binary}
 B_0=\begin{pmatrix}
          I_k & U & V\\
          P U^\TT & I_r & 0\\
          0 & W & C
        \end{pmatrix},
 \qquad
 \begin{array}{ll}
  C_i=J_3-I_3,& V_i=\one_{h_i} e_1^\TT,\\
  W_i=e_2\one_{h_i-1}^\TT. &
 \end{array}
\end{equation}
Here $C,V,W$ are block diagonal with the displayed blocks,
and $e_1,e_2$ in $V_i,W_i$ are distinct unit vectors in
three dimensions. Since $C_i^{-1}=J_3/2-I_3$, eliminating
$C$ replaces $U$ by $U-VC^{-1}W=X/2$. Eliminating $I_k$
then gives
\[
   I_r-P U^\TT X/2=I_r-P\,\operatorname{diag}(b_1,\ldots,b_r),
   \qquad b_j=h_i/4\ \text{in block }i .
\]
This triangular matrix has diagonal one. Its inverse
has first row $q$ given by
$q_1=1$, $q_j=q_{j-1}b_j$ for $2\le j\le r$.
The $q_j$ are nondecreasing positive integers.

We need the whole corresponding row of $B_0^{-1}$.
Direct multiplication gives it as
\[
       w=(-q P U^\TT,\ q,\ q P U^\TT V C^{-1}).
\]
In each block of $U^\TT V$ the rows are $(h_i/2)e_1^\TT$.
Consequently block $i$ of the last part of $w$ is
$(-1,1,1)$ times the sum of those $q_j$ in block $i$
with $j\ge2$. The row is integral. Its first part sums
to $-2\sum_{j=2}^r q_j$, so $w\one=1$. Every entry
has magnitude at most $r q_r$ and one equals $q_r$.

Pad $B_0$ with an identity block if desired to obtain
$B$ of order $n-1\ge 2k+2l$, and extend $w$ with zeros.
The sign matrix
\[
                   A=\begin{pmatrix}
                         1&\one^\TT\\
                         \one&J-2B
                      \end{pmatrix}
\]
is invertible by elimination of its first entry. The row
$(1,-w)$ times $A$ equals $2e_{k+2}^\TT$. Thus for
$j=k+2$ and $R=\max_i|u_i|$,
\begin{equation}\label{eq:row-size}
  q_r\le R\le r q_r,\qquad
  \lp q_r=\sum_i(h_i-1)(\lp h_i-2)-(\lp H-2).
\end{equation}
In particular $\lp q_r=k\lp k+O(k)$. Indeed $k<4H$
and $\sum_i h_i\lp(k/h_i)=O(k)$ by summing
$2H(2+t)2^{-t}$ over $t\ge0$. The terms lost by dropping
one column per block and one extra factor contribute
$O((\lp k)^2)$ bits.

For a prescribed sufficiently large $n$, take the largest
multiple of four $k$ at most
$\lfloor n/2\rfloor-2\lceil\lp n\rceil-2$ and use its binary
expansion for the block sizes. Then $2k+2l\le n-1$
and $k=n/2-O(\lp n)$. This proves the lemma.
\end{proof}

\subsection{Turning counts into distinct inputs}

Negate rows of $A$ as necessary so that
$u^\TT=2e_j^\TT A^{-1}$ is nonnegative, still writing
$A$ for the resulting matrix. Let its rows be $y_i$,
and put $L=\sum_i u_i/2$ and $p_i=u_i/(2L)$. Thus
\[
          \sum_i u_i y_i=2e_j^\TT,\qquad
          p^\TT A=e_j^\TT/L .
\]
The coefficient vector $A^{-1}\one$ gives score one
on each row. Perturb it slightly to remove all cube ties
while preserving these signs. Call its odd homogeneous
threshold $f_0$. The rows are distinct even up to sign
by invertibility. Make the first coordinate the constant
and set
\[
   x_i=y_{i,1}(y_{i,2},\ldots,y_{i,n}),\qquad
   f(x)=f_0(1,x).
\]
The $x_i$ are distinct and $f(x_i)=y_{i,1}$.
In particular $\sum_i u_i f(x_i)=0$ because $j>1$.

Take any $s\ge0$ with $2^s\ge R$, and add $s$ input bits
ignored by $f$, giving $N=n-1+s$ bits. We flip $f$ at
$x_i$ on exactly $u_i$ distinct auxiliary words. For the
rows with positive sign, run through a cyclic list of all
$2^s$ auxiliary words, assigning the next $u_i$ words
to each row in turn. Start again at the same place for
the negative rows. Neither sign repeats a word within a
row, and the two lists consume the same total length.
For every auxiliary word, exactly as many positive as
negative answers change. Thus the mean and each auxiliary
moment cancel in the difference. For the other moments use
$f(x_i)(1,x_i)=y_i$. The resulting Boolean $g$ satisfies
\begin{equation}\label{eq:tight}
  \EE|f-g|=2^{1-N}\sum_i u_i,\qquad
  \|\Ch(f)-\Ch(g)\|_2=2^{2-N}.
\end{equation}
Only coordinate $j$ of the original augmented vector changes.

Choose $s=\lceil\lp R\rceil$. Then $\EE|f-g|\ge 2^{1-n}$
and $N=\tfrac12 n\lp n+O(n)$. Taking
$n=\lfloor\lp(1/\epsilon)\rfloor$ proves the other direction
of Theorem~\ref{th:chow}, even with a Boolean rival. Indeed
$2^{1-n}\ge\epsilon$ and $N-2=\frac12 D\lp D+O(D)$.

\subsection{The smallest positive distance in every large dimension}

For any Boolean pair on $N$ bits, its Chow difference divided
by $2^{1-N}$ is a sum of sign vectors of length $N+1$, one per
disagreement. If the count is odd, the norm of the sum is at
least $\sqrt{N+1}$. If it is even and the sum is nonzero,
the norm is at least two. Thus $2^{2-N}$ is the smallest
possible positive distance for $N\ge3$ whenever attained.
For instance, flipping a dictator on a single edge parallel
to its variable attains it with just two disagreements.

\begin{theorem}\label{th:exact-chow}
For every sufficiently large $N$ an affine threshold and a
Boolean rival on $N$ bits attain Chow distance $2^{2-N}$ with
\[
           \EE|f-g|=2^{-(2+o(1))N/\lp N}.
\]
\end{theorem}

\begin{proof}
We tune the blocks so that little space is left unused.
For a power of two $h\ge4$ use the cost
\[
     c(h)=2h+2+(h-1)(\lp h-2)=(h-1)\lp h+4 .
\]
Starting with budget $N-4$, repeatedly take the largest
block whose cost fits, stopping when fewer than $c(4)=10$
units remain. Since $c(2h)<3c(h)$, there are at most two
copies of any size. Put $a=N-\sum_i c(h_i)$, so
$4\le a\le13$. Use the construction without padding, with
$n=2k+2l+1$ and $s=N-(n-1)$. Equation~\eqref{eq:row-size}
gives
\[
            s=\lp q_r+\lp H-2+a
                \ge \lp(rq_r)\ge\lp R
\]
since $r\le k<4H$. Thus the labels fit. Also
$q_r\le\sum_i u_i\le n r q_r$, so
\[
      \lp\frac1{\EE|f-g|}=N-1-\lp q_r+O(\lp k)
                         =2k+O(\lp k).
\]
Here $l=O(\lp k)$ and $N=k\lp k+O(k)$, whence
$k=(1+o(1))N/\lp N$. Apply~\eqref{eq:tight}.
\end{proof}

In fact, writing $R_N$ for the largest function distance at
this positive minimum, we have
\[
  \lp(1/R_N)=\frac{2N}{\lp N-\lp\lp N+O(1)} .
\]
For the lower bound on the logarithm apply the inverse estimate
in Section~1 with $L=N-2$. For the other direction the construction
gives $2k+O(\lp k)$ in the exponent, and $N/k=\lp k+O(1)
=\lp N-\lp\lp N+O(1)$.

\paragraph{Why the rival is allowed to be any Boolean function.}
If two affine thresholds differ in just one Chow coordinate,
their function distance equals their Chow distance. Hence
at the minimum positive distance on $N\ge4$ bits they
disagree at exactly two inputs. Indeed, the parity argument
then forces a single nonzero coordinate.

To prove the assertion, homogenize both thresholds. For
example $F(t,x)=t f(tx)$ on $N+1$ signs is a homogeneous
threshold, its first moments are $\Ch(f)$, and lifting
both functions preserves their distance. Take strict
normal vectors, perturbing if necessary so both coefficients
on the exceptional coordinate $j$ are nonzero. Reflect that
bit in the second function if needed to align their signs.
This keeps every other moment unchanged. Rescale the normal
vectors by positive factors so their $j$th coefficients
coincide. Write $a,b$ for the resulting normals and
$F,G'$ for their thresholds. Then
\[
     \EE[(F(y)-G'(y))((a-b)\cdot y)]=0
\]
by agreement on the other moments. Every disagreement
would contribute strictly positively, so $F=G'$. The
original functions therefore differ only by reflection
in bit $j$. Along that bit $F$ is monotone in a fixed
direction, so $(F(y)-G(y))y_j$ has a fixed weak sign.
Taking expectations gives the assertion.
\section{Approximation by integer weights}
\begin{proof}[Proof of Theorem~\ref{th:weight}]
\emph{Upper bound.}
Use the same $S'$ as in Section~\ref{sec:reduce}. Multiply
the coefficients by $Q=2^d\sqrt{n+1}$ and round to the nearest
integers. After division by $Q$, the score error has second
moment at most $(n+1)/(4Q^2)$ by independence. Thus the probability
of error of magnitude at least one is at most $2^{-2d}/4$.
Counting also the exceptional set and $|S|<1$, the probability
of failing to obtain the prescribed strict sign is at most
$2^{-2d}/4+2^{-d^2}+2^{-d}$. Setting $z=1$ costs at most a
factor two. The integer norm is at most $QK_d+\sqrt{n+1}$.
This proves the upper bound when $D\le n$.

For $D>n$ use an exact representation. Impose
$f(x)(1,x)\cdot v\ge1$ for every input. A scaled strict
representation is feasible. As in the proof of
Theorem~\ref{thm:core}, the rows span and we can make $n+1$
independent constraints tight. Multiply that solution by the
absolute determinant of the tight square matrix. Cramer's rule
and Hadamard's inequality give integer coefficients of magnitude
at most $(n+1)^{(n+1)/2}$, as needed.

\emph{A hard margin.}
Let $m=\min(n,\lfloor D\rfloor-12)$. In the construction of
Section~\ref{sec:sharp} take the sign matrix of order $m+1$.
Use just the $m$-bit threshold, before introducing the auxiliary
words, and call it $f_*$.
If an affine form $A$ has $f_*(x)A(x)\ge\lambda>0$ at every input,
then its coefficient on variable $j-1$ is at least
$\lambda\sum_i u_i/2$. Indeed, multiply the inequalities on
the selected points $x_i$ by $u_i$ and sum, using
$\sum_i u_i f_*(x_i)(1,x_i)=2e_j^\TT$.
Here $\lp(\sum_i u_i)=\frac12 M\lp M+O(M)$ since $m=M+O(1)$.

For $n\le 2m+2$ let the target ignore all additional signs.
An approximator has some restriction of these signs with error
at most $\epsilon<2^{-m}$, hence it is exact there.
Since variable coefficients are integers, moving its real
constant to a suitable half-integer preserves all answers and
ensures margin at least $1/2$. The loss of a factor $\sqrt n$
in this case is absorbed by $2^{O(M)}$.

\emph{Forcing a margin of order $\sqrt n$.}
For $n>2m+2$ we use the majority selector of
Cortooms~\cite[integer approximation lower bound]{Cortooms},
following Servedio~\cite[Section~3]{Servedio}.
Choose a strict score $H$ of $f_*$ with minimum absolute value
one. Some $x_0$ satisfies $H(x_0)=b_0$ with $b_0=\pm1$.
Use a switch $s$ and $l=n-m-1$ additional signs $z$ with
$R=\sum_{i=1}^l z_i$. The target is the sign of
\[
  (l+1)\big(H(x)-b_0(1+s)/2\big)+R .
\]
When $s=-1$ this gives $f_*$ for all $z$. At $(x_0,1)$ it
gives majority of $z$, with the chosen convention at a tie.

Let the approximating threshold $G$ have score
$A(x)+t s+v\cdot z$. Its error on each fixed $(x,s)$ is at
most $\rho=2^{m+1}\epsilon\le1/1024$. In the majority case
\[
  \EE_z[GR]\ \ge\ \EE|R|-2\sqrt{\rho l}>\sqrt l/4.
\]
Indeed $\EE R^2=l$, $\EE R^4\le3l^2$, and H\"older gives
$(\EE R^2)^3\le(\EE|R|)^2\EE R^4$.
If $v$ has $a$ nonzero entries, the remaining signs have
zero correlation with $G$, so Cauchy--Schwarz bounds the same
expectation by $\sqrt a$. Integrality gives
$\sigma=\|v\|_2\ge\sqrt a>\sqrt l/4$.

For $Y=v\cdot z$, at least $3\sigma^2/4$ of the second moment
comes from $|Y|\ge \sigma/2$. Since $\EE Y^4\le3\sigma^4$,
Cauchy--Schwarz gives this event probability at least $3/16$.
Symmetry gives at least $3/32$ to each tail. On $s=-1$ this
forces $f_*(x)(A(x)-t)\ge\sigma/2$ at every $x$, since the
opposite tail would otherwise force too many errors. Applying
the margin estimate with $\lambda=\sigma/2$ proves the lower
bound on a single variable weight, since $l\ge n/2$.
\end{proof}
\section{Scope and verification}
The leading term in Theorem~\ref{th:chow} leaves an uncertainty
of order $D$ in the logarithm. The examples at the minimum distance
compare a threshold with a general Boolean function. The family of
all thresholds on both sides is a different restriction.
The bounds are existence statements. The proof does not give a new
efficient algorithm for exact reconstruction.

The proof above is a written proof. The accompanying Lean files
check selected algebraic steps, including the second moment within a fixed subset size in Lemma~\ref{ent}, the pointwise sign identity
for a bounded competitor and elimination in the block construction.
The entropy and lattice estimates, the full construction and the
asymptotic theorems have not been formally verified. The finite
tests include complete truth tables for the examples in dimensions
14, 15 and 16. In dimension 14 the construction changes 14 answers
while the unnormalized measurement difference has one nonzero entry
equal to four.

This preprint has not been peer reviewed. William Bergamo set the
research direction, designed and refined the prompts, redirected the
investigations and requested independent challenges and improvements.
OpenAI Astra produced the mathematical arguments, most of the text,
the code and the Lean proofs under his direction. The leading-constant
argument arose during review after identifying the overlap with
Cortooms's order bound.

\end{document}